\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lc}{\operatorname{lc}}

\begin{document}

\title[Irrationality exponent two along quadratic orbits]{Irrationality exponent two for reciprocal sums and
products along quadratic orbits}

\author{Shawn Krisman}

\subjclass[2020]{Primary 11J82; Secondary 11J91, 11B39, 37P05, 11A55}
\keywords{irrationality exponent, Mahler functions, orbits of quadratic polynomials, Lucas numbers, Hankel
determinants, Pad\'e approximation, continued fractions over finite fields, folding lemma}

\begin{abstract}
Let $c$ be an integer with $|c|\ge2$ and let $a$ be an integer whose orbit $a_0=a$, $a_{n+1}=a_n^2+c$ tends to
infinity and never meets $0$. We prove that $\sum_{n\ge0}1/a_n$ has irrationality exponent $2$. More generally this
holds for every monic quadratic $x^2+bx+c\in\mathbb Z[x]$ with $\gcd(b,c)\ne1$, a family that contains Coons's
theorem on the reciprocals of the Fermat numbers. We also prove that for all integers $h\ne0$ and $|t|\ge3$ the
product $\prod_{n\ge0}(1+h/x_n)$, where $x_0=t$ and $x_{n+1}=x_n^2-2$, has irrationality exponent $2$ unless one of
its factors vanishes; for $t=3$ this is $\prod_{n\ge1}(1+h/L_{2^n})$, with $L_n$ the Lucas numbers. These numbers
were known to be transcendental, with two algebraic exceptions among the products; their exact exponents were known
only for $c=0$, for $c=-2$ and for Coons's Fermat-type sums $\sum_n1/(s^{2^n}\pm1)$. In the variable $z$ with $x=z+1/z$ the products are values of Mahler-type functions
at quadratic units, outside the scope of the existing results for $z\mapsto z^d$ at rational points. The proof
combines Pad\'e doubling along the orbit with a criterion: it suffices that the Laurent series at infinity be badly
approximable over $\mathbb Q$, and this follows from bounded partial quotients after reduction modulo one prime.
Modulo a prime dividing $b$ and $c$ the sum becomes $\sum_n x^{-2^n}$, whose Hankel determinants are all $\pm1$ by a folding
argument. For odd $h$ a twist reduces the products modulo $2$ to quadratic power series over $\mathbb F_2$ with
explicit continued fractions whose partial quotients have degree at most $2$. The cases $c=\pm1$ remain open; we
record numerical evidence and a conditional bound.
\end{abstract}

\maketitle

\section{Introduction}

The \emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the supremum of the real numbers $\mu$ for
which $|\xi-a/b|<b^{-\mu}$ has infinitely many solutions $a/b\in\QQ$, $b\ge1$. Every irrational number has
$\mu\ge2$, and almost all real numbers and all algebraic irrationals have $\mu=2$, but exact values for explicit
transcendental numbers remain rare. In this paper we determine the exponent for two families of numbers built from
orbits of quadratic polynomials.

\subsection{Results}
For a polynomial $T$ we write $T^{\circ n}$ for its $n$-th iterate, $T^{\circ0}(x)=x$.

\begin{theorem}\label{thm:A}
Let $c\in\ZZ$ with $|c|\ge2$ and $T(x)=x^2+c$. Let $a\in\ZZ$ be such that $a_n:=T^{\circ n}(a)\ne0$ for all $n\ge0$
and $|a_n|\to\infty$. Then $\xi=\sum_{n\ge0}1/a_n$ is irrational and $\mu(\xi)=2$.
\end{theorem}

For example $\mu\bigl(1+\frac13+\frac1{11}+\frac1{123}+\frac1{15131}+\cdots\bigr)=2$ $(c=2$, $a=1$; the sum is
$1.43243859939622\ldots)$. The orbit of an integer $a$ escapes if $|a|>1+\sqrt{1+|c|}$; an orbit that does not
escape is bounded, hence eventually periodic, and then the series diverges.

The arithmetic hypothesis $|c|\ge2$ is used only through a prime $p$ dividing $c$, for which $T\equiv x^2\pmod p$.
The same argument applies whenever $T$ is congruent to $x^2$ modulo some prime:

\begin{theorem}\label{thm:Agen}
Let $T(x)=x^2+bx+c\in\ZZ[x]$ with $\gcd(b,c)\ne1$ $($this includes $b=c=0)$. Let $a\in\ZZ$ be such that
$a_n:=T^{\circ n}(a)\ne0$ for all $n\ge0$ and $|a_n|\to\infty$. Then $\sum_{n\ge0}1/a_n$ is irrational and has
irrationality exponent $2$.
\end{theorem}

Theorem~\ref{thm:A} is the case $b=0$. The case $T=x^2$, $a=s$, gives the numbers $\sum_ns^{-2^n}$ of Kmo\v{s}ek and
Shallit, which have bounded partial quotients \cite{Km79,Sh79}. The maps $x^2-2x+2$ and $x^2+2x$ have the orbits
$s^{2^n}+1$ and $s^{2^n}-1$ through $s+1$ and $s-1$, so Theorem~\ref{thm:Agen} contains the following known
result.

\begin{corollary}[Coons {\cite{Co13}}]\label{cor:fermat}
For every integer $s\ge2$ the numbers $\sum_{n\ge0}1/(s^{2^n}+1)$ and $\sum_{n\ge0}1/(s^{2^n}-1)$ have irrationality
exponent $2$.
\end{corollary}

Corollary~\ref{cor:fermat} is Coons's theorem; for $s=2$ the first number is the sum of the reciprocals of the
Fermat numbers. The two numbers are not independent: writing $S_\pm=\sum_n1/(s^{2^n}\pm1)$, the identity
$1/(y-1)-1/(y+1)=2/(y^2-1)$ gives $S_--S_+=2(S_--1/(s-1))$, that is, $S_+=2/(s-1)-S_-$. We include it as a consistency check: the present argument recovers it by a different arithmetic
input (Section~\ref{sec:A}).

The second family consists of products along the Chebyshev--Dickson map $D(x)=x^2-2$.

\begin{theorem}\label{thm:B}
Let $h\in\ZZ\setminus\{0\}$ and $t\in\ZZ$ with $|t|\ge3$. Let $x_0=t$, $x_{n+1}=x_n^2-2$, and assume $x_n\ne-h$ for all
$n\ge0$. Then $\Pi_h(t):=\prod_{n\ge0}(1+h/x_n)$ is irrational and $\mu(\Pi_h(t))=2$.
\end{theorem}

If $x_n=-h$ for some $n$ then $\Pi_h(t)=0$. Since $L_{2^{n+1}}=L_{2^n}^2-2$ for $n\ge1$, the case $t=3$ gives
$x_n=L_{2^{n+1}}$, and Theorem~\ref{thm:B} yields:

\begin{corollary}\label{cor:lucas}
Let $L_n$ be the Lucas numbers and $h\in\ZZ\setminus\{0\}$.
\begin{enumerate}
\item If $h\notin\{-3,-7,-47,\ldots\}=\{-L_{2^n}:n\ge1\}$, then $\mu\bigl(\prod_{n\ge1}(1+h/L_{2^n})\bigr)=2$.
\item If moreover $h\ne-1$, then $\mu\bigl(\prod_{n\ge0}(1+h/L_{2^n})\bigr)=2$.
\end{enumerate}
More generally, let $\varepsilon\ne\pm1$ be a real quadratic unit with conjugate $\bar\varepsilon$, let
$V_n=\varepsilon^n+\bar\varepsilon^n$ and $k\ge1$. If $V_{k2^n}\ne-h$ for all $n\ge0$, then
$\mu\bigl(\prod_{n\ge0}(1+h/V_{k2^n})\bigr)=2$.
\end{corollary}

(In (2) the extra factor is $1+h/L_1=1+h$, which vanishes for $h=-1$.) If $h=-L_{2^m}$ with $m\ge1$, the product in
(1) is $0$; omitting the vanishing factor, as in Tachiya's setting, one obtains
$\prod_{1\le n<m}(1+h/L_{2^n})\cdot\Pi_h(L_{2^{m+1}})$, a non-zero rational multiple of $\Pi_h(L_{2^{m+1}})$, whose
irrationality exponent is $2$ by Theorem~\ref{thm:B} at $t=L_{2^{m+1}}$ (no later factor vanishes, since
$L_{2^n}>L_{2^m}$ for $n>m$). For instance
$\prod_{n\ge1}(1+1/L_{2^n})=\frac43\cdot\frac87\cdot\frac{48}{47}\cdots=1.55693645680348\ldots$ has irrationality
exponent~$2$. Two values of $h$ are special: one finds
\begin{equation}\label{eq:algebraic}
\Pi_2(t)=\sqrt{\frac{t+2}{t-2}},\qquad \Pi_{-1}(t)=\frac{\sqrt{t^2-4}}{|t+1|}\qquad(|t|\ge3),
\end{equation}
quadratic irrationals, for which $\mu=2$ is classical; for $t=3$ these are Tachiya's algebraic products
$\prod_{n\ge1}(1+2/L_{2^n})=\sqrt5$ and $\prod_{n\ge1}(1-1/L_{2^n})=\sqrt5/4$ \cite{Ta07,So11}. To prove
\eqref{eq:algebraic}, write $t=Z+Z^{-1}$ with $|Z|>1$ and $z=1/Z$; then $x_n=z^{-2^n}+z^{2^n}$, and
$1+2/x_n=(1+z^{2^n})^2/(1+z^{2^{n+1}})$ and $1-1/x_n=(1+z^{3\cdot2^n})/\bigl((1+z^{2^n})(1+z^{2^{n+1}})\bigr)$, so the
products telescope by $\prod_{n\ge0}(1+w^{2^n})=1/(1-w)$.

\subsection{Background}
\emph{Sums.} By a theorem of Becker \cite{Bec92}, generalised by Duverney, Kurosawa and Shiokawa \cite[Theorems~1.2,
1.3]{DKS19M}, the numbers of Theorems~\ref{thm:A} and~\ref{thm:Agen} are transcendental; the only exceptional map in
their criterion for $\sum_n1/p^{\circ n}(x)$ is Sylvester's $x^2-x+1$, for which $\sum_n1/T^{\circ n}(x)=1/(x-1)$. Finite irrationality measures for
fast converging series of this kind go back to Duverney \cite{Du01}; see \cite{Du24} for recurrences
$u_{n+1}=\alpha u_n^2+O(u_n^\gamma)$. Duverney, Kurosawa and Shiokawa \cite{DKS20} (announced in \cite{DKS19}) proved
$\mu(\sum_n\varepsilon_n/x_n)=\limsup_n\log x_{n+1}/\log x_n$ for rational $x_n$ with $x_{n+1}\ge x_n^2$ under a
condition on the denominators $\delta_n$ of the ratios $x_{n+1}/x_n^2$ ($\log\delta_n=o(\log x_n)$). For
$x_{n+1}=x_n^2+c$ the denominator condition fails for every $c\ne0$, since the denominator of $x_{n+1}/x_n^2$ is at
least $x_n^2/|c|$, and the growth condition $x_{n+1}\ge x_n^2$ fails for $c<0$. The exponent $\mu=2$ was known for
$c=0$ \cite{Km79,Sh79}, for the Fermat-type sums of Coons \cite{Co13} (Corollary~\ref{cor:fermat}), and, in our
earlier paper \cite{Kr26}, for $c=-2$, where $\sum_n1/L_{2^n}$ is the case $a=3$; there the arithmetic input was a
computation modulo~$2$.

\emph{Products.} Tachiya \cite{Ta07} gave necessary and sufficient conditions for the transcendence of products such
as $\prod_n(1+h/L_{2^n})$; in particular $\prod_{n\ge1}(1+h/L_{2^n})$ (omitting vanishing factors) is
transcendental for $h\ne0$ except for $h\in\{-1,2\}$, the values in \eqref{eq:algebraic} (see \cite{So11} for the
statement, and \cite[Introduction]{KTT10} for other quadratic units). Kurosawa, Tachiya and Tanaka \cite{KTT10}
proved algebraic independence results for such products. We know
of no result on their irrationality exponents.

\emph{Mahler numbers.} After Bugeaud's theorem on the Thue--Morse--Mahler numbers \cite{Bug11}, the Hankel--Pad\'e
method was developed by Coons \cite{Co13,Co15}, Guo, Wen and Wu \cite{GWW14}, and Bugeaud, Han, Wen and Yao
\cite{BHWY16}, whose Theorem~4.1 bounds $\mu(f(1/b))$ for power series satisfying $f(z)=\frac{A(z)}{B(z)}+\frac{C(z)}{D(z)}f(z^d)$ at the inverse of an
integer $b\ge2$, in terms of the distribution of non-zero Hankel determinants; Han's Hankel continued fractions
\cite{Han16} supply such determinants for many automatic series. Badziahin \cite{Bdz19} studied the continued
fractions of Mahler products $\prod_tP(x^{-d^t})$ with $\deg P<d$ and showed that $\mu(g(b))=2$ at integers $b$ exactly
when the Laurent series $g$ is badly approximable; Badziahin and Eggins \cite{BE22} gave conditions for
$\prod_t(1+ux^{-3^t}+vx^{-2\cdot3^t})$ to be badly approximable; and Badziahin \cite{Bdz19b} and Rajchert \cite{Raj24}
computed $\mu(f(b))$ exactly from the continued fraction of $f$. All these results concern the map $z\mapsto z^d$ and
integer (or inverse integer) points; Bell, Bugeaud and Coons \cite{BBC15} showed that Mahler numbers $F(1/b)$ are not
Liouville numbers. In the variable $z$ of \eqref{eq:algebraic},
\[
\Pi_h(t)=(1-z^2)\prod_{n\ge0}\bigl(1+hz^{2^n}+z^{2^{n+1}}\bigr),
\]
a Mahler product of Badziahin's type with $\deg P=d=2$, evaluated at the quadratic unit $z=1/Z$. Neither the degree
nor the point is covered by \cite{Bdz19,BE22,BHWY16}. Recent preprints of Zhang \cite{Zh26a,Zh26b} (unrefereed;
the second with a Lean formalisation) compute $\mu(\sum_j\lambda_jN^{-u_j})$ for an integer base $N$ and rational
coefficients of small height; they do not apply here, since writing $1/a_n=\lambda_nN^{-2^n}$ forces
$\log H(\lambda_n)\asymp2^n$.

\subsection{Method}
Let $\phi$ be a monic quadratic polynomial with integer coefficients. All our numbers are, up to rational affine
changes, values $f(t)$ at integers $t$ of Laurent series $f\in x^{-1}\ZZ[[x^{-1}]]$ that converge near infinity and
satisfy an inhomogeneous Mahler-type equation
\begin{equation}\label{eq:FE}
B(x)f(x)=A(x)f(\phi(x))+C(x),\qquad A,B\ \text{monic},\ \deg A=\deg B.
\end{equation}
For the sums $f(x)=\sum_n1/T^{\circ n}(x)$ satisfies $f(x)=1/x+f(T(x))$. Our first ingredient is a criterion
(Theorem~\ref{thm:crit}): \emph{if $f$ is badly approximable over $\QQ$, i.e.\ its continued fraction in
$\QQ((x^{-1}))$ has partial quotients of bounded degree, then $\mu(f(t))=2$ at every integer $t$ of large modulus.} The
proof is the Pad\'e doubling of \cite{BHWY16}, run along the orbit $t,\phi(t),\phi^{\circ2}(t),\ldots$; it needs only
the growth $|\phi^{\circ k}(t)|\asymp X^{2^k}$, where $X$ is the B\"ottcher coordinate, which need not be algebraic.
This is the analogue, for an arbitrary monic quadratic map, of the sufficiency part of Badziahin's equivalence
\cite[Theorem~4]{Bdz19}.

The second ingredient is a way to prove bad approximability: it suffices that the reduction of $f$ modulo a single
prime has partial quotients of bounded degree (Proposition~\ref{prop:reduction}). For the sums of
Theorem~\ref{thm:Agen}, reduction modulo a prime $p$ with $T\equiv x^2\pmod p$ turns $f$ into
$F(x)=\sum_{n\ge0}x^{-2^n}$. By the folding lemma of van der Poorten and Shallit \cite{vdPS92} the continued
fraction of $F$ over $\QQ((x^{-1}))$ has all its partial quotients of the form $x+\epsilon$ with $\epsilon\in\{-2,-1,0,2\}$, and
we deduce $H_e(F)=(-1)^{e(e-1)/2}$ for every Hankel determinant (Theorem~\ref{thm:F}). Hence every Hankel
determinant of $f$ is $\equiv\pm1\pmod p$, in particular non-zero.

For the products with $h$ even the same holds modulo~$2$ after removing the content: $(\Pi_h-1)/2^{v_2(h)}\equiv F$.
For $h$ odd the reduction modulo $2$ is degenerate, $\Pi_h\equiv1/(1+x^{-1})$, and we twist: $(1+x^{-1})\Pi_h=1+2Q$
with $Q\in x^{-1}\ZZ[[x^{-1}]]$, and modulo~$2$, $Q$ becomes $F(x^2)$ if $h\equiv3\pmod4$ and $F(x^2)+F(x+1)$ if
$h\equiv1\pmod4$. Both are quadratic over $\FF_2(x)$, and we compute their continued fractions explicitly
(Lemma~\ref{lem:F2cf}); their partial quotients have degree at most~$2$. The twist changes the multipliers in
\eqref{eq:FE} to polynomials of degree~$3$, which the criterion allows.

Section~\ref{sec:controls} lists cases where the conclusion is false or unknown and the step at which the argument
stops: Sylvester's sequence (rational sum), Cahen's constant ($\mu=3$), $\sum_n1/L_{3^n}$ ($\mu\ge3$), and products with
a vanishing factor. Section~\ref{sec:pm1} discusses the open cases $c=\pm1$, where no prime divides $c$; there we sketch
a conditional bound and record numerical evidence for $\mu=2$. Section~\ref{sec:num} describes numerical checks.

\section{Hankel determinants and continued fractions}\label{sec:hankel}

Let $R$ be a commutative ring and $f=\sum_{k\ge1}c_kx^{-k}\in x^{-1}R[[x^{-1}]]$. For $e\ge0$ put
\[
H_e(f)=\det(c_{i+j+1})_{0\le i,j<e}\qquad(H_0=1).
\]
Let $q_e^f(x)=\sum_{i=0}^e\eta_ix^i$ be the $(e+1)\times(e+1)$ determinant whose rows are $(c_{i+j})_{0\le i\le e}$ for
$j=1,\dots,e$ and $(1,x,\dots,x^e)$ for the last row ($q^f_0=1$). Let $p_e^f$ be the polynomial part of $q_e^ff$ and
$R_e^f=q_e^ff-p_e^f\in x^{-1}R[[x^{-1}]]$. For a non-zero $g=\sum_j g_jx^{-j}$ we write $\ord g$ for the least $j$ with
$g_j\ne0$.

\begin{lemma}\label{lem:pade}
$q_e^f,p_e^f\in R[x]$, $\eta_e=H_e(f)$, and $R_e^f=\sum_{j\ge e+1}\rho_jx^{-j}$ with $\rho_{e+1}=H_{e+1}(f)$. The
construction commutes with ring homomorphisms $R\to R'$.
\end{lemma}

\begin{proof}
The cofactor of $x^e$ is $H_e(f)$. The coefficient of $x^{-j}$ in $q_e^ff$ is $\sum_i\eta_ic_{i+j}$, the determinant
with the last row replaced by $(c_{i+j})_i$; it vanishes for $1\le j\le e$ (repeated row) and equals $H_{e+1}(f)$ for
$j=e+1$. The last statement holds because everything is a polynomial in the $c_k$.
\end{proof}

From now on $K$ is a field. We use $\deg$ on $K((x^{-1}))$ for the largest exponent with a non-zero coefficient
($\deg0=-\infty$), so that $\deg g=-\ord g$ for $g\in x^{-1}K[[x^{-1}]]$.

\begin{lemma}\label{lem:unique}
If $H_e(f)\ne0$ and $Q\in K[x]$ satisfies $\deg Q\le e$ and $\ord(Qf-P)\ge e+1$ for some $P\in K[x]$, then $Q\in K\,q^f_e$.
\end{lemma}

\begin{proof}
The coefficient vector $(Q_0,\dots,Q_e)$ satisfies the $e$ equations $\sum_iQ_ic_{i+j}=0$, $1\le j\le e$. Their
matrix has the non-zero $e\times e$ minor $H_e(f)$, so the solutions form a line, which contains the non-zero
coefficient vector of $q_e^f$ (proof of Lemma~\ref{lem:pade}).
\end{proof}

If $f\in x^{-1}K[[x^{-1}]]$ is not a rational function, it has an infinite continued fraction
$f=[0;a_1,a_2,\dots]$ with $a_n\in K[x]$, $\deg a_n\ge1$. Let $P_n/Q_n$ be its convergents ($P_{-1}=1$, $P_0=0$,
$Q_{-1}=0$, $Q_0=1$, $P_n=a_nP_{n-1}+P_{n-2}$, $Q_n=a_nQ_{n-1}+Q_{n-2}$) and $d_n=\deg Q_n=\sum_{i\le n}\deg a_i$. Then
\cite{Sch00}
\begin{equation}\label{eq:cf}
\begin{gathered}
Q_nP_{n-1}-P_nQ_{n-1}=(-1)^n,\\
Q_nf-P_n=\frac{(-1)^n}{Q_nf_{n+1}+Q_{n-1}},\qquad\deg(Q_nf-P_n)=-d_{n+1},
\end{gathered}
\end{equation}
where $f_{n+1}=[a_{n+1};a_{n+2},\dots]$ is the complete quotient, of degree $\deg a_{n+1}$.

\begin{lemma}[best approximation]\label{lem:best}
Let $f\in K((x^{-1}))$ and let $P_n,Q_n\in K[x]$ $(n\ge0)$ satisfy $Q_nP_{n+1}-P_nQ_{n+1}\in K^\times$,
$\deg Q_n=d_n$ with $0=d_0<d_1<\cdots$, and $\deg(Q_nf-P_n)=-d_{n+1}$. If $P,Q\in K[x]$, $Q\ne0$ and $\deg
Q<d_{n+1}$, then $\deg(Qf-P)\ge-d_{n+1}$.
\end{lemma}

\begin{proof}
There are $\alpha,\beta\in K[x]$ with $Q=\alpha Q_n+\beta Q_{n+1}$ and $P=\alpha P_n+\beta P_{n+1}$, so
$Qf-P=\alpha(Q_nf-P_n)+\beta(Q_{n+1}f-P_{n+1})$. If $\alpha=0$ then $\deg Q\ge d_{n+1}$, which is excluded. If $\beta=0$
then $\deg(Qf-P)=\deg\alpha-d_{n+1}\ge-d_{n+1}$. If $\alpha\beta\ne0$, then $\deg(\beta Q_{n+1})>\deg Q$ forces
$\deg\alpha+d_n=\deg\beta+d_{n+1}$; the two summands then have the distinct degrees $\deg\alpha-d_{n+1}$ and
$\deg\beta-d_{n+2}<\deg\beta-d_n=\deg\alpha-d_{n+1}$, so $\deg(Qf-P)=\deg\alpha-d_{n+1}\ge-d_{n+1}$.
\end{proof}

The following correspondence is classical; we include the short proof.

\begin{proposition}\label{prop:hankelcf}
Let $f\in x^{-1}K[[x^{-1}]]\setminus K(x)$ have convergent degrees $d_0<d_1<\cdots$. Then $H_e(f)\ne0$ if and only if
$e\in\{d_n:n\ge0\}$. For $e=d_n$ we have $R^f_e=\frac{H_e(f)}{\lc(Q_n)}(Q_nf-P_n)$; in particular
$\ord R^f_{d_n}=d_{n+1}$.
\end{proposition}

\begin{proof}
For $Q=\sum_{i<e}Q_ix^i$ the coefficient of $x^{-j}$ in $Qf$ is $\sum_iQ_ic_{i+j}$, so $H_e(f)=0$ if and only if some
$Q\ne0$ with $\deg Q\le e-1$ has $\ord(Qf-P)\ge e+1$, $P$ the polynomial part of $Qf$. If $e=d_n$ with $n\ge1$, such
a $Q$ would contradict Lemma~\ref{lem:best} (applied with $n-1$) by \eqref{eq:cf}. If $d_n<e<d_{n+1}$, then $Q=Q_n$ is
such a polynomial, since $\ord(Q_nf-P_n)=d_{n+1}\ge e+1$. Finally, for $e=d_n$ Lemma~\ref{lem:unique} gives
$q^f_e=\lambda Q_n$, and comparing leading coefficients gives $\lambda=H_e(f)/\lc(Q_n)$; then $p^f_e=\lambda P_n$ because
$\deg(Q_nf-P_n)<0$.
\end{proof}

\begin{definition}
A series $f\in x^{-1}K[[x^{-1}]]$ is \emph{badly approximable over $K$} if $f\notin K(x)$ and the partial quotients of
its continued fraction have bounded degree. By Proposition~\ref{prop:hankelcf} this holds with $\deg a_n\le g$ for all $n$ if and
only if every $g$ consecutive integers $e\ge0$ contain one with $H_e(f)\ne0$.
\end{definition}

(For the converse direction note that a rational $f$ has $H_e(f)=0$ for all large $e$.)

\begin{proposition}[reduction]\label{prop:reduction}
Let $f\in x^{-1}\ZZ[[x^{-1}]]$, let $p$ be a prime and let $\bar f\in x^{-1}\FF_p[[x^{-1}]]$ be its reduction. If $\bar f$ is
badly approximable over $\FF_p$ with partial quotients of degree $\le g$, then $f$ is badly approximable over $\QQ$ with
partial quotients of degree $\le g$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:pade}, $H_e(f)\bmod p=H_e(\bar f)$, which is non-zero for every convergent degree $e$ of $\bar f$
by Proposition~\ref{prop:hankelcf} over $\FF_p$. These $e$ have gaps at most $g$, and $H_e(f)\ne0$ for all of them;
apply Proposition~\ref{prop:hankelcf} over $\QQ$.
\end{proof}

\begin{remark}
In the setting of Proposition~\ref{prop:reduction}, if $d$ is a convergent degree of $\bar f$, then $d$ is a
convergent degree of $f$ over $\QQ$ and $\ord R^f_d\le d+g$: the next convergent degree of $f$ is at most the next one
of $\bar f$. In particular the Pad\'e remainders used below have order between $d+1$ and $d+g$, with a non-zero
leading coefficient.
\end{remark}

\section{A criterion for irrationality exponent two}\label{sec:crit}

\subsection{Setting}\label{ssec:setting}
Throughout this section we fix:
\begin{itemize}
\item $\phi(x)=x^2+b_1x+b_0\in\ZZ[x]$, and $s_\phi=|b_1|+|b_0|$, $r_\phi=3+2s_\phi$;
\item $A,B,C\in\ZZ[x]$ with $A,B$ monic of the same degree $\delta\ge1$;
\item $r_0\ge r_\phi$ such that $A$ and $B$ have no zeros in $|x|\ge r_0$;
\item $f=\sum_{k\ge1}c_kx^{-k}$ with $c_k\in\ZZ$, converging on $|x|>r_0$ and satisfying
$B(x)f(x)=A(x)f(\phi(x))+C(x)$ there.
\end{itemize}
By Lemma~\ref{lem:growth}(1) below, $\phi$ maps $\{|x|>r_0\}$ into itself, so the functional equation makes sense.

\begin{theorem}\label{thm:crit}
In this setting, suppose that $f$ is badly approximable over $\QQ$. Then for every $t\in\ZZ$ with $|t|>r_0$ the number
$f(t)$ is irrational and $\mu(f(t))=2$. More precisely, if the partial quotients of $f$ have degree at most $g$, then
$\mu(f(t))\le(2+g/L)/(1-(g+2\delta)/L)$ for every integer $L>g+2\delta$.
\end{theorem}

The rest of this section proves Theorem~\ref{thm:crit}. In applications the given number $\xi$ is $\alpha f(t)+\beta$
with $\alpha,\beta\in\QQ$, $\alpha\ne0$, which has the same irrationality exponent as $f(t)$.

\subsection{Growth along the orbit}

\begin{lemma}\label{lem:growth}
Let $t\in\CC$ with $|t|\ge r_\phi$ and $t_j=\phi^{\circ j}(t)$.
\begin{enumerate}
\item $|t_{j+1}|\ge3|t_j|$ for all $j\ge0$.
\item The limit $X=\lim_j|t_j|^{2^{-j}}$ exists, $X\ge|t|/2>1$, and $\bigl|\log|t_j|-2^j\log X\bigr|\le2s_\phi/|t_j|\le
2s_\phi3^{-j}$ for all $j$.
\item Let $A\in\CC[x]$ be monic of degree $\delta$ with $A(t_j)\ne0$ for all $j$. There is $K_A\ge1$ with
$K_A^{-1}\le X^{-\delta(2^k-1)}\prod_{j<k}|A(t_j)|\le K_A$ for all $k\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $|t_{j+1}|\ge|t_j|^2-|b_1||t_j|-|b_0|\ge|t_j|(|t_j|-s_\phi)\ge3|t_j|$ by induction, since $|t_j|\ge r_\phi\ge1$.

(2) Write $t_{j+1}=t_j^2(1+w_j)$ with $w_j=b_1/t_j+b_0/t_j^2$, so $|w_j|\le s_\phi/|t_j|\le\frac12$, and put
$\eta_j=\log|1+w_j|$; then $|\eta_j|\le2|w_j|\le2s_\phi/|t_j|$ and $\eta_j\ge-\log2$. From
$\log|t_j|=2^j\log|t|+\sum_{i<j}2^{j-1-i}\eta_i$ we get $2^{-j}\log|t_j|\to\log X:=\log|t|+\sum_{i\ge0}2^{-1-i}\eta_i$,
hence $\log X\ge\log|t|-\log2$, and $\log|t_j|-2^j\log X=-\sum_{i\ge j}2^{j-1-i}\eta_i$, whose modulus is at most
$\sup_{i\ge j}|\eta_i|\le2s_\phi/|t_j|$ by (1).

(3) Let $\alpha=\max_i|\alpha_i|$ over the roots $\alpha_i$ of $A$. For $|y|\ge2\alpha$,
$\bigl|\log|A(y)|-\delta\log|y|\bigr|\le\sum_i|\log|1-\alpha_i/y||\le2\delta\alpha/|y|$. By (1) this holds for $y=t_j$ with
$j\ge j_0$, and $\sum_j|t_j|^{-1}<\infty$. Hence $\log\prod_{j<k}|A(t_j)|=\delta\sum_{j<k}\log|t_j|+O(1)$, and by (2)
$\sum_{j<k}\log|t_j|=(2^k-1)\log X+O(1)$.
\end{proof}

\subsection{Doubling}
Let $q_0,p_0\in\ZZ[x]$ and define recursively
\begin{equation}\label{eq:doubling}
q_{k+1}=B\cdot(q_k\circ\phi),\qquad p_{k+1}=A\cdot(p_k\circ\phi)+C\cdot(q_k\circ\phi),\qquad R_k=q_kf-p_k.
\end{equation}

\begin{lemma}\label{lem:double}
$q_k,p_k\in\ZZ[x]$, and on $|x|>r_0$,
\[
q_k=\Bigl(\prod_{j<k}B\circ\phi^{\circ j}\Bigr)\cdot(q_0\circ\phi^{\circ k}),\qquad
R_k=\Bigl(\prod_{j<k}A\circ\phi^{\circ j}\Bigr)\cdot(R_0\circ\phi^{\circ k}).
\]
\end{lemma}

\begin{proof}
Integrality is clear. By the functional equation,
$R_{k+1}=q_k(\phi)\bigl(Bf-C\bigr)-Ap_k(\phi)=q_k(\phi)Af(\phi)-Ap_k(\phi)=A\cdot R_k(\phi)$; induct.
\end{proof}

\begin{lemma}\label{lem:bounds}
Let $d$ be such that $H_d(f)\ne0$, and run \eqref{eq:doubling} with $q_0=q^f_d$, $p_0=p^f_d$. Let $\nu=\ord R_0$ and
assume $\nu<\infty$. Let $t\in\CC$ with $|t|>r_0$ and let $X$ be as in Lemma~\ref{lem:growth}. There are $K\ge1$ and $k_0$
such that for all $k\ge k_0$
\[
|q_k(t)|\le KX^{2^k(d+\delta)},\qquad K^{-1}X^{-2^k(\nu-\delta)}\le|R_k(t)|\le KX^{-2^k(\nu-\delta)}.
\]
\end{lemma}

\begin{proof}
Let $r=r_0+1$, $M=\max_{|x|=r}|R_0(x)|$ and $R_0=\sum_{j\ge\nu}\rho_jx^{-j}$, $\rho_\nu\ne0$. By Cauchy's estimate
$|\rho_j|\le Mr^j$, so for $|y|\ge Y:=\max(2r,4Mr^{\nu+1}/|\rho_\nu|)$ we have
$|R_0(y)-\rho_\nu y^{-\nu}|\le2Mr^{\nu+1}|y|^{-\nu-1}\le\frac12|\rho_\nu||y|^{-\nu}$. Also $|q_0(y)|\le
\bigl(\sum_i|\eta_i|\bigr)|y|^d$ for $|y|\ge1$. By Lemma~\ref{lem:growth}(2), $|t_k|=X^{2^k}e^{O(1)}$, so $|t_k|\ge Y$
for large $k$. Since $A$ and $B$ have no zeros in $|x|\ge r_0$, Lemma~\ref{lem:growth}(3) applies to both, and
Lemma~\ref{lem:double} gives the claim (the factors $X^{\pm\delta}$ are absorbed into $K$).
\end{proof}

\subsection{A transference lemma}
We use the following criterion from \cite[Lemma~5.1]{Kr26}, a variant of \cite[Lemma~4.1]{AR09}.

\begin{lemma}\label{lem:A}
Let $\xi\in\RR$, $\mathcal A,\mathcal B\ge1$, $\mathcal C>1$, $c_1,c_2,c_3>0$ and $N_0\ge1$. Suppose that for every integer
$N\ge N_0$ there are integers $p_N$ and $q_N\ne0$ with
\[
|q_N|\le c_2\mathcal A^N,\qquad c_1\mathcal B^{-N}\le|q_N\xi-p_N|\le c_3\mathcal C^{-N}.
\]
Then $\xi\notin\QQ$ and $\mu(\xi)\le\max\{1+\log\mathcal A/\log\mathcal C,\ \log(\mathcal A\mathcal B)/\log\mathcal C\}$.
\end{lemma}

\begin{proof}
If $\xi=a/b$ then $0<|q_N\xi-p_N|$ forces $|q_N\xi-p_N|\ge1/b$, contradicting $q_N\xi-p_N\to0$. Given $a/b$ with $b$
large enough that $c_3\mathcal C^{-N_0}\ge1/(2b)$, let $N\ge N_0$ be minimal with $c_3\mathcal C^{-N}<1/(2b)$; then $N>N_0$
and $\mathcal C^N\le2c_3\mathcal Cb$. If $aq_N\ne bp_N$, then
$|\xi-a/b|\ge\frac1{b|q_N|}-\frac1{2b|q_N|}\ge(2c_2b\mathcal A^N)^{-1}\gg b^{-1-\log\mathcal A/\log\mathcal C}$. If
$aq_N=bp_N$, then $|\xi-a/b|=|q_N\xi-p_N|/|q_N|\ge(c_1/c_2)(\mathcal A\mathcal B)^{-N}\gg b^{-\log(\mathcal A\mathcal B)/\log\mathcal C}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:crit}}
Let $g$ bound the degrees of the partial quotients of $f$ over $\QQ$, and let $\mathcal E=\{e\ge0:H_e(f)\ne0\}$. By
Proposition~\ref{prop:hankelcf}, $\mathcal E=\{d_n\}$ contains $0$, every $g$ consecutive integers meet $\mathcal E$, and
for $d=d_n\in\mathcal E$ the remainder $R^f_d$ has order $\nu(d)=d_{n+1}\in[d+1,d+g]$ and a non-zero leading
coefficient.

Fix $t\in\ZZ$ with $|t|>r_0$ and let $X>1$ be as in Lemma~\ref{lem:growth}. Fix an integer $L>g+2\delta$, put
$\lambda=1-(g+2\delta)/L>0$ and $W=\mathcal E\cap[0,2L)$, a finite set. Let $K$ and $k^*$ be the maxima over $d\in W$
of the constants $K$ and $k_0$ of Lemma~\ref{lem:bounds}, and let $N_0\ge2^{k^*}L$ be an integer so large that
$KX^{-\lambda N_0}<1$.

Let $N\ge N_0$. Choose $k$ with $2^kL\le N<2^{k+1}L$, so $k\ge k^*$, and put $n=\lfloor N/2^k\rfloor\in[L,2L)$. The
$g$ consecutive integers $n-\delta-g,\dots,n-\delta-1$ lie in $[0,2L)$, so one of them, say $d$, lies in $W$. Put
$N'=2^k(d+\delta)$; then
\[
N-2^k(g+1)<N'<N .
\]
Run \eqref{eq:doubling} from $(q^f_d,p^f_d)$ and put $q_N=q_k(t)$, $p_N=p_k(t)\in\ZZ$, so that $q_Nf(t)-p_N=R_k(t)$.
With $\nu=\nu(d)\in[d+1,d+g]$, Lemma~\ref{lem:bounds} gives $|q_N|\le KX^{N'}\le KX^N$ and
\begin{align*}
|R_k(t)|&\ge K^{-1}X^{-2^k(\nu-\delta)}\ge K^{-1}X^{-2^k(d+g-\delta)}\ge K^{-1}X^{-(1+g/L)N},\\
|R_k(t)|&\le KX^{-2^k(\nu-\delta)}\le KX^{-2^k(d+1-\delta)}\le KX^{-\lambda N},
\end{align*}
because $2^k(d+g-\delta)=N'+2^k(g-2\delta)\le N+2^kg$ and $2^k(d+1-\delta)=N'-2^k(2\delta-1)>N-2^k(g+2\delta)$, and
$2^k\le N/L$. In particular $q_N\ne0$ for every $N\ge N_0$: otherwise $R_k(t)=-p_N\in\ZZ$, while
$0<|R_k(t)|\le KX^{-\lambda N}\le KX^{-\lambda N_0}<1$.
Lemma~\ref{lem:A} with $\mathcal A=X$, $\mathcal B=X^{1+g/L}$ and $\mathcal C=X^\lambda$
shows that $f(t)$ is irrational and
\[
\mu(f(t))\le\max\Bigl\{1+\frac1\lambda,\ \frac{2+g/L}\lambda\Bigr\}=\frac{2+g/L}{1-(g+2\delta)/L}.
\]
Letting $L\to\infty$ gives $\mu(f(t))\le2$, hence $=2$. \qed

\begin{remark}
The proof uses about $f$ only that the non-zero Hankel determinants have bounded gaps; then the Pad\'e
remainders at those indices have order at most $d+g$ automatically. In \cite[Theorem~4.1]{BHWY16} the
distribution of non-zero Hankel determinants is a hypothesis with a parameter $\vartheta$, and $\vartheta=1$
corresponds to bad approximability. The B\"ottcher coordinate $X$ enters only as the base of the exponential
estimates; it is in general not known to be algebraic. The degree loss $\delta$ per doubling step and the gap
$g$ cost only $O(1/L)$.
\end{remark}

\section{The series $\sum_n x^{-2^n}$}\label{sec:F}

Let $F(x)=\sum_{n\ge0}x^{-2^n}\in\ZZ[[x^{-1}]]$ and $f_N=\sum_{n=0}^Nx^{-2^n}$. We write $[0;a_1,\dots,a_m]$ for
$1/(a_1+1/(a_2+\cdots+1/a_m))$.

\begin{lemma}[folding {\cite{vdPS92}}]\label{lem:folding}
Let $a_1,\dots,a_m,y$ be elements of a field, and $p_m/q_m=[0;a_1,\dots,a_m]$ with $p_m,q_m$ the continuants. Then,
whenever both sides are defined,
\[
[0;a_1,\dots,a_m,y,-a_m,\dots,-a_1]=\frac{p_m}{q_m}+\frac{(-1)^m}{yq_m^2}.
\]
\end{lemma}

\begin{proof}
Put $\Lambda(a)=\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$, $J=\Lambda(0)$ and
$S=\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right)$. The value of $[b_0;b_1,\dots,b_n]$ is the ratio of the
entries of the first column of $\Lambda(b_0)\cdots\Lambda(b_n)$. Here
$M:=\Lambda(a_1)\cdots\Lambda(a_m)=\left(\begin{smallmatrix}q_m&q_{m-1}\\p_m&p_{m-1}\end{smallmatrix}\right)$, since
$JM=\left(\begin{smallmatrix}p_m&p_{m-1}\\q_m&q_{m-1}\end{smallmatrix}\right)$, and
$p_{m-1}q_m-p_mq_{m-1}=(-1)^m$. As $\Lambda(-a)=-S\Lambda(a)S$ and the $\Lambda(a)$ are symmetric,
$\Lambda(-a_m)\cdots\Lambda(-a_1)=(-1)^mSM^{\mathsf T}S$, whose first column is
$(-1)^m(q_m,-q_{m-1})^{\mathsf T}$. Then
$M\Lambda(y)(q_m,-q_{m-1})^{\mathsf T}=\bigl(yq_m^2,\ yp_mq_m+(-1)^m\bigr)^{\mathsf T}$, and applying $J$ gives the
value $(yp_mq_m+(-1)^m)/(yq_m^2)$.
\end{proof}

\begin{proposition}\label{prop:fold}
For $N\ge1$, $f_N=[0;a^{(N)}_1,\dots,a^{(N)}_{2^N}]$ with $a^{(1)}=(x-1,x+1)$ and, for $m=2^N$ and $a=a^{(N)}$,
\[
a^{(N+1)}=(a_1,\dots,a_{m-1},\ a_m+1,\ a_m-1,\ a_{m-1},\dots,a_1).
\]
All partial quotients are of the form $x+\epsilon$ with $\epsilon\in\ZZ$, and $a^{(N+1)}_i=a^{(N)}_i$ for $i<2^N$.
\end{proposition}

\begin{proof}
$[0;x-1,x+1]=(x+1)/((x-1)(x+1)+1)=(x+1)/x^2=f_1$. Assume the claim for $N$. The partial quotients being monic and
linear, $q_m$ is monic of degree $m=2^N$, and $p_m/q_m$ is in lowest terms. Since $f_N=P/x^m$ with
$P=\sum_{n\le N}x^{m-2^n}$ and $P(0)=1$, also $P/x^m$ is in lowest terms, so $q_m=x^m$. As $m$ is even,
Lemma~\ref{lem:folding} with $y=1$ gives $[0;a_1,\dots,a_m,1,-a_m,\dots,-a_1]=f_N+x^{-2m}=f_{N+1}$. Finally
$a+1/(1+1/w)=(a+1)+1/(-w-1)$, applied with $a=a_m$ and $w=[-a_m;-a_{m-1},\dots,-a_1]$, for which
$-w-1=[a_m-1;a_{m-1},\dots,a_1]$, gives the stated word.
\end{proof}

The first partial quotients are $x-1,x+2,x,x,x-2,x,x+2,x,x-2,x+2,x,x-2,\ldots$. For $N\ge2$ the last entry of
$a^{(N)}$ is $a_1=x-1$, so each folding step creates the entries $x$ and $x-2$; hence every partial quotient other
than the first is $x$ or $x\pm2$.

\begin{theorem}\label{thm:F}
$H_e(F)=(-1)^{e(e-1)/2}$ for every $e\ge0$. Consequently, for every prime $p$ the reduction of $F$ modulo $p$ is
badly approximable over $\FF_p$, with all partial quotients of degree~$1$, and so is $F$ over $\QQ$.
\end{theorem}

\begin{proof}
Let $a_1,a_2,\dots$ be the stable sequence of Proposition~\ref{prop:fold} and $P_e/Q_e$ the convergents of
$[0;a_1,a_2,\dots]$; so $Q_e\in\ZZ[x]$ is monic of degree $e$ and $Q_eP_{e-1}-P_eQ_{e-1}=(-1)^e$. Fix $e$ and choose $N$
with $2e+1<2^{N+1}$ and $e<2^N$. By \eqref{eq:cf} for the finite fraction $f_N=[0;a_1,\dots,a_{2^N}]$,
$Q_ef_N-P_e=(-1)^e/(Q_e\zeta+Q_{e-1})$ with $\zeta=[a_{e+1};\dots,a_{2^N}]$ of degree $1$ and leading coefficient $1$,
so $Q_ef_N-P_e=(-1)^ex^{-e-1}+O(x^{-e-2})$. Since $\deg Q_e(F-f_N)=e-2^{N+1}<-e-1$,
\begin{equation}\label{eq:Fapprox}
Q_eF-P_e=(-1)^ex^{-e-1}+O(x^{-e-2})\qquad(e\ge0).
\end{equation}
Lemma~\ref{lem:best} applies to $(P_e,Q_e)$ with $d_e=e$, so, exactly as in the proof of
Proposition~\ref{prop:hankelcf}, $H_e(F)\ne0$ for all $e$. By Lemma~\ref{lem:unique}, $q^F_e=H_e(F)Q_e$, hence
$R^F_e=H_e(F)(Q_eF-P_e)$, and comparing the coefficient of $x^{-e-1}$ with Lemma~\ref{lem:pade} gives
$H_{e+1}(F)=(-1)^eH_e(F)$. With $H_0=1$ this gives the formula. The remaining statements follow from
Proposition~\ref{prop:hankelcf}, since $H_e(F)\bmod p=\pm1\ne0$.
\end{proof}

\begin{remark}
In particular \eqref{eq:Fapprox} shows that $[0;a_1,a_2,\dots]$ is the continued fraction of $F$, a classical fact
\cite{Km79,Sh79,vdPS92}.
\end{remark}

\begin{corollary}\label{cor:f2}
Let $f_2\in\FF_2((x^{-1}))$ be the reduction of $F$ modulo $2$. Then $f_2^2+f_2=1/x$ and $f_2=[0;x+1,x,x,x,\dots]$.
\end{corollary}

\begin{proof}
In characteristic $2$, $f_2^2=\sum_{n\ge0}x^{-2^{n+1}}=f_2-x^{-1}$. Reduce the integer polynomials $P_e,Q_e$ of the
proof of Theorem~\ref{thm:F} modulo $2$. Since every partial quotient other than $a_1=x-1$ is $x$ or $x\pm2$, the
reduced partial quotients are $\bar a_1=x+1$ and $\bar a_n=x$ for $n\ge2$, and $\bar P_e/\bar Q_e$ are the convergents
of $y:=[0;x+1,x,x,\dots]\in\FF_2((x^{-1}))$, with $\bar Q_e$ monic of degree $e$. By \eqref{eq:cf} over $\FF_2$,
$\deg(\bar Q_ey-\bar P_e)=-e-1$, and reducing \eqref{eq:Fapprox} modulo $2$ gives $\deg(\bar Q_ef_2-\bar P_e)=-e-1$.
Hence $\deg\bigl(\bar Q_e(f_2-y)\bigr)\le-e-1$, that is, $\deg(f_2-y)\le-2e-1$ for every $e$, and $f_2=y$.
\end{proof}

\section{Proof of Theorems~\ref{thm:A} and~\ref{thm:Agen}}\label{sec:A}

Let $T(x)=x^2+bx+c\in\ZZ[x]$ and let $p$ be a prime dividing $b$ and $c$ (any prime if $b=c=0$). Put
\[
G_T(x)=\sum_{n\ge0}\frac1{T^{\circ n}(x)},\qquad E_n(u)=u^{2^n}T^{\circ n}(1/u)\in\ZZ[u].
\]
Then $E_0=1$ and $E_{n+1}=E_n^2+bu^{2^n}E_n+cu^{2^{n+1}}$, so $E_n(0)=1$ and $E_n\equiv1\pmod{p\ZZ[u]}$ by induction.

\begin{lemma}\label{lem:GT}
Let $r_T=3+2(|b|+|c|)$. The series $G_T$ converges locally uniformly on $|x|>r_T$, the function $G_T$ satisfies
$G_T(x)=1/x+G_T(T(x))$ there, and $G_T(x)=\sum_{k\ge1}c_kx^{-k}$ with $c_k\in\ZZ$. Modulo $p$, $\sum_kc_kx^{-k}\equiv F(x)$
coefficientwise.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:growth}(1), $|T^{\circ n}(x)|\ge3^n|x|$ for $|x|\ge r_T$, which gives convergence and the functional
equation. For $|u|<1/r_T$ we have $E_n(u)\ne0$, so $u^{2^n}/E_n(u)=1/T^{\circ n}(1/u)$ is analytic there, with Taylor
series in $u^{2^n}\ZZ[[u]]$ because $E_n(0)=1$. The sum converges uniformly on compact subsets of $|u|<1/r_T$, so its
Taylor coefficients are the (finite) sums of those of the terms; they are integers. Finally $E_n=1+pW_n$ gives
$1/E_n=\sum_j(-pW_n)^j\equiv1\pmod p$, so $G_T(1/u)\equiv\sum_nu^{2^n}=F(1/u)\pmod p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Agen} (and Theorem~\ref{thm:A})]
By Lemma~\ref{lem:GT} and Lemma~\ref{lem:pade}, $H_e(G_T)\equiv H_e(F)=\pm1\pmod p$ (Theorem~\ref{thm:F}), so
$H_e(G_T)\ne0$ for every $e$ and $G_T$ is badly approximable over $\QQ$ with all partial quotients of degree $1$
(Proposition~\ref{prop:hankelcf}). The setting of Section~\ref{ssec:setting} holds with $\phi=T$, $A=B=x$, $C=1$,
$\delta=1$ and $r_0=r_T$. Since $|a_n|\to\infty$ there is $n_0$ with $|a_{n_0}|>r_T$, and
\[
\sum_{n\ge0}\frac1{a_n}=\sum_{n<n_0}\frac1{a_n}+G_T(a_{n_0}).
\]
Theorem~\ref{thm:crit} gives $\mu(G_T(a_{n_0}))=2$, and a rational shift does not change $\mu$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fermat}]
For $T=x^2-2x+2$ we have $T(y+1)=y^2+1$, so the orbit of $s+1$ is $s^{2^n}+1$; for $T=x^2+2x$ we have $T(y-1)=y^2-1$,
so the orbit of $s-1$ is $s^{2^n}-1$ $(s\ge2)$. In both cases $\gcd(b,c)=2$, and the orbits escape and avoid $0$.
\end{proof}

\begin{remark}
For $T=x^2-2$ the input used in \cite{Kr26} was the computation of $G_T\bmod2$; here the reduction modulo~$2$ of
Theorem~\ref{thm:F} plays that role. For odd $c$ the reduction modulo $2$ is useless:
$x^2+c\equiv(x+1)^2\pmod2$, and $G_T\bmod2$ is then a root of $y^4+y=1/x+1/(x+1)^2$, which is not badly
approximable (numerically; see Section~\ref{sec:pm1}). Reduction modulo an odd prime divisor of $c$ is what makes
odd $|c|\ge3$ accessible.
\end{remark}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:B}

Let $D(x)=x^2-2$, $h\in\ZZ\setminus\{0\}$, and
\[
P(x)=\prod_{n\ge0}\Bigl(1+\frac h{D^{\circ n}(x)}\Bigr),\qquad E_n(u)=u^{2^n}D^{\circ n}(1/u)\in\ZZ[u].
\]
Now $E_0=1$, $E_{n+1}=E_n^2-2u^{2^{n+1}}$, so $E_n\equiv1\pmod2$, hence $E_n^2\equiv1\pmod 4$ and
\begin{equation}\label{eq:E4}
E_n\equiv1+2u^{2^n}\pmod 4\qquad(n\ge1).
\end{equation}
Let $r_D=\max(7,2|h|+3)$. For $|x|\ge r_D$, Lemma~\ref{lem:growth}(1) gives $|D^{\circ n}(x)|\ge3^n|x|>2|h|$, so the
product converges locally uniformly to a non-vanishing analytic function on $|x|>r_D$, and
\begin{equation}\label{eq:PFE}
P(x)=\frac{x+h}x\,P(D(x)).
\end{equation}
As in Lemma~\ref{lem:GT}, $P(1/u)=\prod_n\bigl(1+hu^{2^n}/E_n(u)\bigr)\in1+u\ZZ[[u]]$ is its Laurent expansion.

\subsection{Even $h$}
Write $h=2^sh'$ with $s\ge1$ and $h'$ odd, and put $Q=(P-1)/2^s$. Expanding the product,
$P(1/u)-1=\sum_{\emptyset\ne I}h^{|I|}\prod_{n\in I}u^{2^n}/E_n$, so $Q\in x^{-1}\ZZ[[x^{-1}]]$ and
$Q(1/u)\equiv h'\sum_nu^{2^n}/E_n\equiv F(1/u)\pmod2$. By \eqref{eq:PFE},
\[
xQ(x)=(x+h)Q(D(x))+h'.
\]
By Lemma~\ref{lem:pade} and Theorem~\ref{thm:F}, $H_e(Q)\equiv H_e(F)\pmod2$ is odd for every $e$, so $Q$ is badly approximable over $\QQ$ with all partial quotients
of degree $1$. The setting of Section~\ref{ssec:setting} holds with $\phi=D$, $A=x+h$, $B=x$, $C=h'$, $\delta=1$ and
$r_0=r_D$.

\subsection{Odd $h$: the twist}
Put $P^\sharp(x)=(1+x^{-1})P(x)$. Using $P(D(x))=\frac{D(x)}{D(x)+1}P^\sharp(D(x))$ and $D(x)+1=(x-1)(x+1)$, \eqref{eq:PFE}
becomes
\begin{equation}\label{eq:twistFE}
B(x)P^\sharp(x)=A(x)P^\sharp(D(x)),\qquad A=(x+h)(x^2-2),\quad B=x^2(x-1).
\end{equation}
Modulo $2$, $P(1/u)\equiv\prod_n(1+u^{2^n})=1/(1-u)$, so $P^\sharp(1/u)=(1+u)P(1/u)\equiv(1+u)/(1-u)\equiv1\pmod 2$.
Hence $Q:=(P^\sharp-1)/2\in x^{-1}\ZZ[[x^{-1}]]$, and \eqref{eq:twistFE} gives
\[
B(x)Q(x)=A(x)Q(D(x))+C(x),\qquad C=\frac{A-B}2=\frac{h+1}2x^2-x-h\in\ZZ[x].
\]
The setting of Section~\ref{ssec:setting} holds with $\phi=D$, $\delta=3$ and $r_0=r_D$ (the zeros of $A$ and $B$ lie in
$|x|\le\max(|h|,2)$).

Let $f_2=\sum_{n\ge0}x^{-2^n}\in\FF_2((x^{-1}))$, the reduction of $F$. By Corollary~\ref{cor:f2} it satisfies
$f_2^2+f_2=1/x$ and $f_2=[0;x+1,x,x,x,\dots]$.

\begin{lemma}\label{lem:Qmod2}
Write $h=1+2\epsilon$. Modulo $2$,
\[
\bar Q=f_2(x)+x^{-1}+(1+\epsilon)f_2(x+1)=\begin{cases}f_2(x^2),&h\equiv3\pmod4,\\ f_2(x^2)+f_2(x+1),&h\equiv1\pmod4.\end{cases}
\]
In particular $\bar Q^2+\bar Q=x^{-2}$ if $h\equiv3\pmod4$, and $\bar Q^2+\bar Q=x^{-2}+(x+1)^{-1}$ if $h\equiv1\pmod4$.
\end{lemma}

\begin{proof}
Let $u=1/x$ and $m=2^n$. By \eqref{eq:E4}, $1/E_n\equiv1+2[n\ge1]u^m\pmod4$, where $[n\ge1]$ is $1$ for $n\ge1$ and $0$
for $n=0$. Since $2h\equiv2\pmod4$,
\[
1+\frac{hu^m}{E_n}\equiv1+u^m+2\epsilon u^m+2[n\ge1]u^{2m}=(1+u^m)(1+2w_n)\pmod4,
\]
where $w_n=(\epsilon u^m+[n\ge1]u^{2m})/(1+u^m)$.
Using $\prod_n(1+u^{2^n})=1/(1-u)$ and $(1+2a)(1+2b)\equiv1+2(a+b)\pmod4$, we get
$P(1/u)\equiv(1-u)^{-1}(1+2\sum_nw_n)$ and, since $(1+u)/(1-u)=1+2u/(1-u)$,
$P^\sharp(1/u)\equiv1+2\bigl(u/(1-u)+\sum_nw_n\bigr)\pmod4$. Hence, in $\FF_2[[u]]$,
\[
\bar Q=\frac u{1+u}+\epsilon S+\sum_{n\ge1}\frac{u^{2^{n+1}}}{1+u^{2^n}},\qquad S:=\sum_{n\ge0}\frac{u^{2^n}}{1+u^{2^n}}.
\]
In characteristic $2$, $u^m/(1+u^m)=(x+1)^{-m}$, so $S=f_2(x+1)$, and $u^{2m}/(1+u^m)=u^m+u^m/(1+u^m)$, so the last sum is
$(f_2-u)+(S-u/(1+u))$. This gives $\bar Q=f_2+u+(1+\epsilon)S$. Finally $f_2(x)+x^{-1}=\sum_{n\ge1}x^{-2^n}=f_2(x^2)$,
and the quadratic equations follow from $f_2^2+f_2=1/x$ applied at $x^2$ and at $x+1$.
\end{proof}

\begin{lemma}\label{lem:F2cf}
Over $\FF_2((x^{-1}))$:
\begin{enumerate}
\item $f_2(x^2)=[0;x^2+1,x^2,x^2,x^2,\dots]$;
\item $f_2(x^2)+f_2(x+1)=[0;x+1,\overline{x^2,x,x}]$, where the bar denotes the periodic block.
\end{enumerate}
In both cases all partial quotients have degree at most $2$.
\end{lemma}

\begin{proof}
(1) Substitute $x\mapsto x^2$ in $f_2=[0;x+1,x,x,\dots]$ (Corollary~\ref{cor:f2}).

(2) The map $\zeta\mapsto[x^2;x,x,\zeta]=x^2+1/(x+1/(x+1/\zeta))$ sends the disc $\{\deg(\zeta-x^2)\le-1\}$ into itself
and is a contraction there (each inversion contracts distances, since $1/\alpha-1/\beta=(\beta-\alpha)/(\alpha\beta)$),
so it has a fixed point $\zeta$, with $\zeta=[x^2;x,x,x^2,x,x,\dots]$. Clearing denominators in
$\zeta=x^2+(x\zeta+1)/((x^2+1)\zeta+x)$ gives $(x^2+1)\zeta^2+(x^4+x^2)\zeta+x^3+1=0$, that is,
\begin{equation}\label{eq:zeta}
\zeta^2=x^2\zeta+\frac{x^2+x+1}{x+1}.
\end{equation}
Let $Y=[0;x+1,\zeta]=\zeta/\Delta$ with $\Delta=(x+1)\zeta+1$. Then $Y^2+Y=\zeta(\zeta+\Delta)/\Delta^2=\zeta(x\zeta+1)/\Delta^2$,
and by \eqref{eq:zeta}
\begin{gather*}
\Delta^2=(x^2+1)\zeta^2+1=(x^4+x^2)\zeta+x^3,\\
\zeta(x\zeta+1)=(x^3+1)\zeta+\frac{x(x^2+x+1)}{x+1}.
\end{gather*}
Multiplying the second identity by $x^2(x+1)$ gives $(x^6+x^5+x^3+x^2)\zeta+x^5+x^4+x^3$, which equals
$(x^2+x+1)\Delta^2$. Hence $Y^2+Y=(x^2+x+1)/(x^2(x+1))=x^{-2}+(x+1)^{-1}$. The two roots of $U^2+U=x^{-2}+(x+1)^{-1}$
differ by $1$; one has degree $\le-1$ and the other degree $0$. Both $Y$ and $f_2(x^2)+f_2(x+1)$ have degree $\le-1$
(Lemma~\ref{lem:Qmod2}), so they are equal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For odd $h$, Lemmas~\ref{lem:Qmod2} and~\ref{lem:F2cf} show that $\bar Q$ is badly approximable over $\FF_2$ with
partial quotients of degree $\le2$, so $Q$ is badly approximable over $\QQ$ with partial quotients of degree $\le2$
(Proposition~\ref{prop:reduction}). For even $h$ this was shown above with degree $1$. Since $|t|\ge3$, the orbit
satisfies $x_n=X_0^{2^n}+X_0^{-2^n}$ for $n\ge1$, where $X_0>1$ and $X_0+X_0^{-1}=|t|$, so $x_n\to\infty$; choose $n_0$
with $x_{n_0}>r_D$. As no factor vanishes,
\[
\Pi_h(t)=\gamma\,P(x_{n_0}),\qquad\gamma=\prod_{n<n_0}\Bigl(1+\frac h{x_n}\Bigr)\in\QQ^\times .
\]
For even $h$, $P(x_{n_0})=1+2^sQ(x_{n_0})$; for odd $h$,
$P(x_{n_0})=\frac{x_{n_0}}{x_{n_0}+1}\bigl(1+2Q(x_{n_0})\bigr)$. In both cases Theorem~\ref{thm:crit} applied to $Q$
at $t=x_{n_0}$ gives $\mu(Q(x_{n_0}))=2$, and $\Pi_h(t)$ is a non-constant rational affine function of $Q(x_{n_0})$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lucas}]
Since $V_{2m}=V_m^2-2(\varepsilon\bar\varepsilon)^m$, the sequence $y_j=V_{k2^j}$ satisfies $y_{j+1}=y_j^2-2$ for $j\ge0$ if
$\varepsilon\bar\varepsilon=1$ or $k$ is even, and for $j\ge1$ otherwise. If $\varepsilon\bar\varepsilon=1$ then
$|V_k|=|\varepsilon^k+\varepsilon^{-k}|>2$, so $|y_0|\ge3$. If $\varepsilon\bar\varepsilon=-1$ and $k$ is odd, then
$V_k\ne0$ (otherwise $\bar\varepsilon^k=-\varepsilon^k$ and $\varepsilon^{2k}=1$), so $y_1=V_k^2+2\ge3$, and the
product is $(1+h/V_k)\,\Pi_h(y_1)$. If $\varepsilon\bar\varepsilon=-1$ and $k$ is even, $|y_0|=|V_k|\ge3$ as in the first case
applied to $\varepsilon^2$. Theorem~\ref{thm:B} applies. For the Lucas numbers ($\varepsilon=(1+\sqrt5)/2$, $k=1$) we
have $y_0=L_1=1$ and $y_j=L_{2^j}$, which gives (1) and (2).
\end{proof}

\section{Where the method stops}\label{sec:controls}

The doubling (Lemma~\ref{lem:double}) only uses a functional equation, and it is available for many numbers whose
exponent is larger than $2$. In each such case the argument must break down, and it does so at the arithmetic input.

\begin{enumerate}
\item \emph{Sylvester's sequence.} For $T=x^2-x+1$, $T(y)-1=y(y-1)$ gives $1/y=1/(y-1)-1/(T(y)-1)$, so
$G_T(x)=1/(x-1)$ and $\sum_n1/s_n=1$ for $s_0=2$. Here $\gcd(b,c)=1$, no prime makes $T\equiv x^2$, and indeed
$H_e(G_T)=0$ for all $e\ge2$.
\item \emph{Cahen's constant.} The number $\sum_n(-1)^n/(s_n-1)$ has $\mu=3$ \cite{DS20}. Its function
$\Gamma(x)=\sum_n(-1)^n/(T^{\circ n}(x)-1)$ satisfies $(x-1)\Gamma(x)=-(x-1)\Gamma(T(x))+1$ and admits a doubling of the same kind,
but $54$ of the Hankel determinants $H_e(\Gamma)$ with $e\le60$ vanish (and modulo $2$ the partial quotient degrees
roughly double at each step), so $\Gamma$ is not badly approximable and Theorem~\ref{thm:crit} does not apply.
\item \emph{$\sum_n1/L_{3^n}$ and $\sum_n1/F_{3^n}$.} Since $L_m\mid L_{3m}$ and $F_m\mid F_{3m}$, the
partial sums have denominators $B_K$ with errors $\ll B_K^{-3}$, so $\mu\ge3$ \cite[Remark~7.1]{Kr26}. The Lucas sum
is $\sum_n1/U^{\circ n}(1)$ with $U(x)=x^3+3x$; there is a tripling analogue of the doubling, and
$U\equiv x^3\pmod3$, but the reduction $\sum_nx^{-3^n}$ has $H_4=0$ (a zero row). The device gives nothing, as it
must.
\item \emph{Vanishing factors.} For $t=3$ and $h\in\{-3,-7\}$ the product $\Pi_h(3)$ is $0$. In the proof the
reduction $\Pi_h(t)=\gamma P(x_{n_0})$ holds with $\gamma=0$, so the conclusion for $P(x_{n_0})$ says nothing about
$\Pi_h(t)$. (Numerically, the integer linear forms $q_k(3)\Pi_h(3)-p_k(3)$ built from the doubling at $t=3$ vanish
exactly, so they give no lower bound.)
\item \emph{Algebraic values.} For $h\in\{-1,2\}$ the values \eqref{eq:algebraic} are quadratic irrationals; the
conclusion $\mu=2$ is consistent with Roth's theorem (and with Lagrange's theorem on periodic continued fractions;
numerically the partial quotients of $\Pi_{-1}(3)$ and $\Pi_2(3)$ are at most $3$ and $4$).
\item \emph{$c=0$.} For $T=x^2$ Theorem~\ref{thm:Agen} reproves $\mu(\sum_ns^{-2^n})=2$, which also follows from the
bounded partial quotients of these numbers \cite{Km79,Sh79}.
\end{enumerate}

\section{The cases $c=\pm1$}\label{sec:pm1}

For $T=x^2\pm1$ no prime divides $c$, and Theorem~\ref{thm:A} does not apply. Let $g_c(x)=\sum_n1/T^{\circ n}(x)$.

\subsection{Modulo $2$} Here $x^2\pm1\equiv(x+1)^2\pmod 2$, and $T^{\circ n}(x)\equiv x^{2^n}$ or $(x+1)^{2^n}$ modulo $2$
according as $n$ is even or odd. Hence $\bar g=g_c\bmod2$ satisfies the Frobenius-type equation
\[
\bar g^4+\bar g=\frac1x+\frac1{(x+1)^2}\qquad\text{in }\FF_2((x^{-1})).
\]
Numerically its continued fraction is not badly approximable: at convergent degree $5\cdot2^m$ there is a partial
quotient of degree $2^{m+1}$, and the ratio of consecutive large gaps is exactly $7/5$, up to degree $15{,}000$. Only
a finite bound can come from this prime. Writing $\mathcal E_2$ for the set of $e$ such that both $e$ and $e+1$ are
convergent degrees of $\bar g$ (so that $H_e(g_c)$ and $H_{e+1}(g_c)$ are odd), the argument of
Theorem~\ref{thm:crit} gives the following conditional statement, whose proof we only sketch.

\begin{proposition}[conditional; proof sketched]\label{prop:pm1}
Let $c=\pm1$ and let $a\in\ZZ$ with $|T^{\circ n}(a)|\to\infty$ and $T^{\circ n}(a)\ne0$. If consecutive elements
$e<e'$ of $\mathcal E_2$ satisfy $\limsup(e'+1)/(e+1)\le\varrho$, then $\mu\bigl(\sum_n1/T^{\circ n}(a)\bigr)\le2\varrho$.
\end{proposition}

\begin{proof}[Sketch]
For $d\in\mathcal E_2$ we have $\ord R^{g_c}_d=d+1$ with leading coefficient $H_{d+1}(g_c)\ne0$. Given $N$, choose
$k$ with $2^kL\le N<2^{k+1}L$ and the largest $d\in\mathcal E_2$ with $d+1\le\lfloor N/2^k\rfloor$; then $2^kd\ge
N(1-2/L)/\varrho'$ with $\varrho'\to\varrho$ as $L\to\infty$. Lemma~\ref{lem:bounds} with $\delta=1$ and $\nu=d+1$ gives
$|q_N|\ll X^N$, $X^{-N}\ll|R_k|\ll X^{-2^kd}$, and Lemma~\ref{lem:A} gives $\mu\le2/\lambda$ with $\lambda\to1/\varrho$.
\end{proof}

The numerical pattern suggests $\varrho=7/5$ (the supremum of $(e'+1)/(e+1)$ over $e\ge e_0$ decreases to $7/5$:
$1.425$ at $e_0=39$, $1.4016$ at $e_0=639$), which would give $\mu\le14/5$ for $c=\pm1$. This bound is conditional on
the self-similar structure of the continued fraction of $\bar g$, which we have not proved.

\subsection{Other primes and the case $c=1$}
For $c=1$ we have $T\equiv x^2-2\pmod 3$, so $g_1\equiv G_{x^2-2}\pmod 3$, where $G_{x^2-2}=\sum_n1/D_{2^n}$ is the
Chebyshev--Dickson series of \cite{Kr26}. By Proposition~\ref{prop:reduction} and Theorem~\ref{thm:crit}, $\mu=2$ for
$c=1$ would follow from:

\begin{conjecture}\label{conj:F3}
$G_{x^2-2}\bmod 3$ is badly approximable over $\FF_3$.
\end{conjecture}

Numerically its partial quotients have degree at most $2$ up to convergent degree $9{,}998$, and the same holds
modulo $5,7,11,13$. Over $\QQ$, the exact computation gives $H_e(g_1)=0$ for $e\le90$ exactly when
$e\in\{3,6,12,24,48\}$, and modulo $2^{61}-1$ the only zeros for $e\le400$ are at $e=3\cdot2^k$. These zeros are
isolated, so the partial quotients of $g_1$ over $\QQ$ up to convergent degree $400$ have degree at most $2$.

For $c=-1$ no prime of this kind is available: neither $c$ nor $c+2$ has a prime factor. Modulo $p\in\{2,3,5,7,11,13\}$ the continued fraction
of $g_{-1}$ shows self-similar gaps of $2$-power degree at different places for different $p$. Over $\QQ$, however,
$H_e(g_{-1})\ne0$ for all $e\le400$ (checked modulo $2^{61}-1$), so its partial quotients up to convergent degree $400$ are linear.

\begin{conjecture}
$g_1$ and $g_{-1}$ are badly approximable over $\QQ$. Consequently $\mu\bigl(\sum_n1/T^{\circ n}(a)\bigr)=2$ for
$T=x^2\pm1$ and every integer $a$ with escaping orbit.
\end{conjecture}

\section{Numerical checks}\label{sec:num}

All computations use exact integer or finite field arithmetic (python-flint); the scripts and their output are in
the ancillary directory \texttt{anc/}. We describe what was checked; none of it is used in the proofs.

\emph{Continued fractions of the numbers.} For each number we computed a rational approximation with an error far
below the square of its denominator and the certified part of its simple continued fraction ($40{,}000$--$75{,}000$
partial quotients, with denominators $q_n$ up to $10^{20{,}000}$--$10^{39{,}000}$). Since
$\mu(\xi)=2+\limsup_n\log a_{n+1}/\log q_n$, we report $\tau=\max\{\log a_{n+1}/\log q_n:q_n>10^{200}\}$ over the
computed range; values near $0$ are consistent with $\mu=2$ and values near $1$ with $\mu=3$.

\begin{center}
\small
\begin{tabular}{lll}
\toprule
number & parameters & $\tau$\\
\midrule
$\sum_n1/T^{\circ n}(a)$, $T=x^2+c$ & $c\in\{\pm2,\pm3,\pm4,\pm5,6,7\}$ & $0.0080$--$0.0169$\\
\quad (all with $a\in\{3,4,-5\}$) & $c=0$ & $0.0035$--$0.0042$\\
 & $c=-1$ & $0.0099$--$0.0144$\\
 & $c=1$: $a\in\{3,4\}$; $a=-5$ & $0.019$--$0.020$; $0.053$\\
$\Pi_h(3)$ & $h\in\{-6,-5,-2,1,3,4,5,6,7\}$ & $0.0080$--$0.0142$\\
$\Pi_h(4)$ & $h=-3$ & $0.0113$\\
$\Pi_h(3)$, algebraic & $h=-1$; $h=2$ & $0.0024$; $0.0030$\\
Cahen's constant & & $1.0003$\\
$\sum_n1/L_{3^n}$; $\sum_n1/F_{3^n}$ & & $1.0013$; $1.0015$\\
\bottomrule
\end{tabular}
\end{center}

For $c=1$, $a=-5$ the orbit $-5,26,677,\ldots$ passes through the orbit of the critical point
($0\mapsto1\mapsto2\mapsto5\mapsto26$); the largest partial quotients grow slowly and $\tau$ decreases from $0.053$ at
$q_n\approx10^{265}$ to $0.006$ at $q_n\approx10^{17340}$.

\emph{Doubling.} For several $(T,d)$ and $(h,d)$ we checked exactly that $p_k$ is the polynomial part of $q_kf$, that
$\deg q_k=2^k(d+\delta)-\delta$ and $\ord R_k=2^k(\nu-\delta)+\delta$ for $k\le3$, and that the leading coefficient of
$R_k$ does not change. At the integer points, $-\log|R_k(t)|/\log|q_k(t)|$ approaches $(\nu-\delta)/(d+\delta)$:
for $T=x^2+4$, $d=5$, $t=3$ it is $0.8321$ at $k=9$ (limit $5/6$); for the twisted product with $h=5$, $d=7$, $\nu=8$,
$t=3$ it is $0.4941$ (limit $1/2$); for $h=3$, $d=6$, $\nu=7$, $t=4$ it is $0.4437$ (limit $4/9$).

\emph{Arithmetic inputs.} $H_e(F)=(-1)^{e(e-1)/2}$ for $e\le300$, and the folding word reproduces $f_N$ for $N\le8$;
$G_T\equiv F$ modulo a prime $p\mid c$ up to $x^{-399}$, and $H_e(G_T)\equiv\pm1\pmod p$ for $e\le60$, for $17$ values
of $c$; the same for nine maps $x^2+bx+c$ with $\gcd(b,c)\ne1$, with $H_e(G_T)\ne0$ for $e\le60$; for $16$ odd values
of $h$, $\bar Q$ computed from the integer series satisfies the equation of Lemma~\ref{lem:Qmod2} and has the
continued fraction of Lemma~\ref{lem:F2cf} up to convergent degree about $197$; for nine even $h$,
$H_e(\Pi_h)=2^{se}\cdot(\text{odd})$ for $e\le40$. The closed forms \eqref{eq:algebraic} agree with the products to
$200$ digits for $t\in\{3,4,-5,7\}$.

\emph{Ancillary files.} \texttt{common.py} (series and Berlekamp--Massey profiles), \texttt{hankel\_smoke},
\texttt{cf\_smoke}, \texttt{cf\_bigpq} (continued fractions of the numbers), \texttt{verify\_doubling},
\texttt{f2\_cf}, \texttt{odd\_c\_mod2}, \texttt{odd\_c\_exact}, \texttt{modp\_cf}, \texttt{oddc\_device\_check},
\texttt{fredholm\_hankel}, \texttt{check\_paper}, and an independent set \texttt{gate/j1}, \texttt{gate/j2},
\texttt{gate/j34} written for the internal review, and a second independent set \texttt{wc/wc\_checks} (Hankel
determinants, reductions, doubling and $\FF_2$ continued fractions) and \texttt{wc/wc\_cf} (certified continued
fractions of the numbers and of the controls) written for a final review of the whole argument, each with its
\texttt{.log} or \texttt{.json} output.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}